\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{mathpazo,amssymb,mathtools,microtype}
\usepackage[a4paper,textwidth=155mm,textheight=234mm,centering,headheight=15pt,headsep=7mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{154960}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered=true,
 pdftitle={Ramanujan's partition congruences from weighted shells of the E8 lattice},
 pdfsubject={Partition congruences, harmonic polynomials and formal theta series}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathcal E}
\newcommand{\M}{\mathcal M}
\newcommand{\Sspace}{\mathcal S}
\newcommand{\T}{\mathcal T}
\newcommand{\W}{\mathcal W}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\half}{\tfrac12}
\newcommand{\wt}{\operatorname{wt}}
\title[Ramanujan's partition congruences and the lattice $E_8$]{Ramanujan's partition congruences from\\ weighted shells of the \texorpdfstring{$E_8$}{E8} lattice}
\author[M. Davidson]{Morley Davidson}
\address{Department of Mathematical Sciences, Kent State University, Kent, OH 44242, USA}
\date{28 December 2026}
\hypersetup{pdfauthor={Morley Davidson}}

\makeatletter
\let\manuscriptdate\@date
\let\@date\@empty
\renewcommand{\@setauthors}{%
  \begingroup
  \centering
  {\large\scshape\authors\par}
  \vskip 4pt
  {\small\manuscriptdate\par}
  \endgroup
  \vskip 12pt}
\makeatother
\begin{document}
\begin{abstract}
We give a common elementary proof of Ramanujan's partition congruences
modulo $5$, $7$, $11$ and their squares.
For each prime we determine the generating series of both progressions
to one power of the prime beyond the asserted divisibility.
The proof counts vectors in scaled copies of the lattice $E_8$ and
uses a formal theta identity to reduce the calculation to finitely many
coefficients.
For the six congruences it suffices to compute through the coefficient
of $q^{55}$.
Keeping the first correction to the Euler product also gives the
congruences modulo $125$ and $1331$ and explains why the progression
modulo $343$ requires a further extraction.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}
Let $p(n)$ denote the number of unrestricted partitions of $n$, with
$p(0)=1$ and $p(n)=0$ for negative integers $n$.
For each of the primes $\ell=5,7,11$ and for $a=1,2$,
Ramanujan's congruences assert that
\begin{equation}\label{six}
           24n\equiv1\pmod{\ell^a}
       \quad\Longrightarrow\quad p(n)\equiv0\pmod{\ell^a}.
\end{equation}
Why does the same assertion hold for $a=3$ at five and eleven,
yet fail at seven?
At the first positive index in the progression we have
$24\cdot243\equiv1\bmod343$, whereas $p(243)\equiv245\bmod343$.
We shall trace the difference to a single coefficient in a calculation
with weighted sums on the Gosset lattice.

We write $\E=\E(q)=\prod_{j\ge1}(1-q^j)$ for Euler's product and
put $\Delta=q\E^{24}$.
Counting the multiplicities of the possible parts independently in
a partition gives the familiar expansion
$\sum_{n\ge0}p(n)q^n=\E^{-1}$.

I had been showing Euler's pentagonal number expansion to someone
outside mathematics and explaining the multiplicativity of Ramanujan's
tau function.
I thought of Edward Frenkel's \emph{Love and Math} \cite{Frenkel}
and his wish to share the mysteries of mathematics.
Remembering the example of conductor eleven, I showed them his
Numberphile video on the Langlands program \cite{Numberphile}.
As soon as we finished watching, it occurred to me to ask AI
for help in finding elementary proofs.
The link with partitions is already visible in the two generating series.
Euler's product occurs to the twenty-fourth power in $\Delta$,
which generates the tau function, and to the power $-1$ in the
partition series.

We use the divisor sums $\sigma_j(n)=\sum_{d\mid n}d^j$ and the two series
\begin{equation}\label{xy}
 X=1+240\sum_{n\ge1}\sigma_3(n)q^n,\qquad
 Y=1-504\sum_{n\ge1}\sigma_5(n)q^n .
\end{equation}
Since $-24\delta\equiv1\bmod\ell^2$ for $\delta=(\ell^2-1)/24$,
the same shift serves for both progressions in \eqref{six}
and leads us to consider the two generating series
\[
                 P_j(q)=\sum_{n\ge0}p(\ell^j n-\delta)q^n
                             \qquad(j=1,2).
\]

\begin{samepage}
\begin{theorem}\label{main}
For the indicated choices of $\delta$, $G$ and $c$,
\begin{equation}\label{data}
\begin{array}{c|ccc}
 \ell&\delta&G&c\\ \hline
  5&1&\Delta&3\\
  7&2&\Delta&5\\
 11&5&\Delta X^2&4
\end{array}
\end{equation}
the following congruences hold coefficientwise in the ring of integral
power series,
\begin{align}
           \E(q^\ell)P_1(q)&\equiv \ell G(q)\pmod{\ell^2},\label{one}\\
           \E(q)P_2(q)&\equiv c\ell^2 G(q)\pmod{\ell^3}.\label{two}
\end{align}
\end{theorem}
\end{samepage}

Both Euler products have constant coefficient one, so the two
congruences imply \eqref{six} on dividing by the corresponding product.
The first nonnegative indices are $4,5,6$ for the primes and
$24,47,116$ for their squares.
Since $[q]G=1$, each progression contains a partition number with
exactly the asserted divisibility, already at its first index.

\begin{corollary}\label{third}
For every nonnegative integer $m$ the following further congruences hold,
\begin{align*}
 p(125m+99)&\equiv0\pmod{125},&
 p(1331m+721)&\equiv0\pmod{1331},\\
 p(2401m+2301)&\equiv0\pmod{343},&
 p(243)&\equiv245\pmod{343}.
\end{align*}
\end{corollary}

\subsection{Earlier work}
Ramanujan's published papers \cite{Ram19,Ram21} and the manuscript
edited by Berndt and Ono \cite{BO} contain the origins of these
congruences.
In particular, \cite[\S18, (18.7)--(18.8)]{BO} treats the passage
from a congruence for $\E(q^{11})P_1$ modulo $121$ to the divisibility
of $p(121n-5)$.
Watson \cite{Watson} proved the prime-power results at five and
seven, with the exponent at seven modified to $\lfloor a/2\rfloor+1$.
Lehner \cite{Lehner} treated the modulus $1331$, and Atkin \cite{Atkin}
proved the result for all powers of eleven.

The extra digits in Theorem~\ref{main} can also be read off from
more general results on prime powers.
To see the precise correspondence, put $B=G/\Delta$ and use the
binomial congruence $\E(q^\ell)\equiv\E^\ell\bmod\ell$.
After removing the initial factor $q$ from each progression,
\eqref{one} and \eqref{two} become
\begin{align*}
 \sum_{m\ge0}p(\ell m+\ell-\delta)q^m
      &\equiv \ell\,\E^{24-\ell} B\pmod{\ell^2},\\
 \sum_{m\ge0}p(\ell^2m+\ell^2-\delta)q^m
      &\equiv c\ell^2\,\E^{23} B\pmod{\ell^3}.
\end{align*}
These are the first two cases of Lovejoy and Ono
\cite[Corollary~3.2]{LO} at five and of Jameson
\cite[Corollaries~2.2 and~2.3]{Jameson} at seven and eleven.
At eleven the normalized Eisenstein series of weight eight in
Jameson's formulas is $X^2$, an identity also obtained in
Section~\ref{theta} below.

For other approaches, Ono \cite[Theorem~6]{Ono} obtains the three
square moduli using core partitions, and Zagier \cite{Zagier}
treats the three primes by binary theta series.
Bringmann, Craig and Ono \cite{BCO} express the generating series
at a prime in terms of traces on forms of weight $\ell-1$.

\subsection{The method of proof}
The product $q^\delta\E^{\ell^2-1}=\Delta^\delta$ suggests using
$\Delta^\delta$ in place of $q^\delta/\E$ when selecting coefficients
whose indices are multiples of $\ell$.
The ratio $\E^{\ell^2}$ reduces modulo $\ell$ to $\E(q^{\ell^2})$,
whose exponents are still divisible by $\ell$ after the first
selection, so we can take this factor outside both sums.
The first correction to this substitution will account for a factor
$1/2$ in the calculation of $c$.

We separate the argument with Euler products from the proof of the
coefficient identities it requires.
To prove these identities, we exhibit bases for certain spaces of
series in which each basis element is a weighted sum over the
shells of $E_8$.
The effect of selecting every $\ell$th coefficient then follows by
counting vectors in sublattices, with a correction supported on indices
divisible by $\ell$.
The count is a special case of the harmonic lattice correspondence
of Chenevier and Lannes \cite[Ch.~V, Lemma~4.9]{CL}, and the general
spanning theorem is due to Waldspurger
\cite[\S7, Theorem~7.4 and its corollary]{EZ}.
We give elementary proofs of the statements needed here, using
formal series and a family of harmonic polynomials depending on
one integer parameter.
In particular no modular transformation law or dimension formula
is required.

\section{Two selections of coefficients}\label{extract}
On power series with nonnegative integral exponents define the
operators $U$ and $V$ by
\[
       U\sum_{n\ge0}a_nq^n=\sum_{n\ge0}a_{\ell n}q^n,\qquad
       Vf=f(q^\ell).
\]
Comparison of coefficients gives $U(f\,Vg)=g\,Uf$, which allows
us to remove a factor involving only powers of $q^\ell$ before
making a selection.
In our notation the partition series satisfy $P_j=U^j(q^\delta/\E)$
for $j=1,2$.
Put $F=\Delta^\delta$ and supplement the entries of \eqref{data}
with the following auxiliary quantities,
\begin{equation}\label{aux}
\begin{array}{c|cccc}
 \ell&H&m&r&J\\ \hline
 5 &X &0&1&0\\
 7 &Y &2&2&\Delta\\
 11&XY&4&7&0
\end{array}.
\end{equation}
Here $m$ is chosen to give $GH^m$ the same weight as $F$ when
$\Delta,X,Y$ are assigned weights $12,4,6$ respectively.

\begin{proposition}\label{input}
For each prime $\ell$ the series and constants in the corresponding
rows of \eqref{data} and \eqref{aux} satisfy
\begin{align}
 UF&\equiv\ell GH^m\pmod{\ell^2},\label{UF}\\
 UG&\equiv r\ell G,\qquad
 U(GH)\equiv2r\ell GH\pmod{\ell^2},\label{UG}\\
 U^2F&\equiv\ell U(GH^m)\pmod{\ell^3},\qquad
 U^2(FH)\equiv0\pmod{\ell^2},\label{U2}\\
 U(FG)&\equiv J\pmod\ell .\label{UFG}
\end{align}
\end{proposition}

We prove Proposition~\ref{input} in Section~\ref{tests}, after establishing
the finite test on which the calculation rests.
The gain of a power of $\ell$ between \eqref{UF} and the first
congruence in \eqref{U2} will follow by applying an operator to the
error term in a fixed space of series.

\begin{lemma}\label{euler}
Write $R=\E^\ell/(V\E)=1+\ell L$, where $L$ is an integral
series of constant coefficient zero.
Then $H\equiv1\bmod\ell$, and the first correction to the Euler
product is given by
\begin{equation}\label{corr}
                     L\equiv\frac{H-1}{2\ell}\pmod\ell .
\end{equation}
\end{lemma}
\begin{proof}
The binomial theorem applied to each factor of the product gives
$R\equiv1\bmod\ell$, which proves the integrality of $L$.
In the logarithm of $\E^\ell$ we expand each $\log(1-q^j)$
in powers of $q^j$, and subtracting $\log(V\E)$ cancels precisely
those terms whose exponent of $q^j$ is divisible by $\ell$.
Dividing the remaining terms by $\ell$ gives the formal identity
\[
             \frac{\log R}{\ell}
                =-\sum_{j\ge1}\sum_{\substack{t\ge1\\\ell\nmid t}}
                              \frac{q^{jt}}{t}.
\]
We may reduce this identity modulo $\ell$ in the ring of rationals
whose denominators are prime to $\ell$.
Indeed the expansion of $\log(1+\ell L)/\ell$ reduces to $L$, since
$\ell^{i-1}/i$ is divisible by $\ell$ in this ring for $i\ge2$.
By \eqref{xy} and the identity $XY=1-264\sum_{n\ge1}\sigma_9(n)q^n$
proved in Lemma~\ref{formal}, we have
\[
 H=1+\kappa_\ell\sum_{n\ge1}\sigma_{\ell-2}(n)q^n,\qquad
       (\kappa_5,\kappa_7,\kappa_{11})=(240,-504,-264).
\]
Since $\kappa_\ell\equiv-2\ell\bmod\ell^2$ in all three cases,
Fermat's congruence $1/t\equiv t^{\ell-2}\bmod\ell$ for $\ell\nmid t$
gives \eqref{corr} on summing over the divisors of each index.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} from Proposition~\ref{input}]
To bring the factor $V^2\E$ into the calculation, we multiply
$R^\ell$ by $VR$ and obtain $R^\ell\,VR=\E^{\ell^2}/(V^2\E)$.
Combining this relation with $24\delta=\ell^2-1$ gives the exact
product identity
\[
              q^\delta\,\frac{V^2\E}{\E}
                       =F R^{-\ell}(VR)^{-1}.
\]
Applying $U$ and drawing out the factors in $q^\ell$ gives
\begin{equation}\label{exact}
                  (V\E)P_1=R^{-1}U(FR^{-\ell}).
\end{equation}
In the binomial expansion of $R^{-\ell}$, the linear term is
$-\ell^2 L$ and the quadratic term is divisible by $\ell^3$,
as are all subsequent terms.
Since \eqref{UF} makes $UF$ divisible by $\ell$, the quadratic
term in the expansion of the outside factor $R^{-1}$ makes no
contribution modulo $\ell^3$.
The two expansions in \eqref{exact} thus give the congruence
\begin{equation}\label{expand}
          (V\E)P_1\equiv UF-\ell L\,UF-\ell^2 U(FL)\pmod{\ell^3}.
\end{equation}
Reducing this expression modulo $\ell^2$ and using \eqref{UF}
proves \eqref{one}, since $H\equiv1\bmod\ell$.
If we now apply $U$ to \eqref{one}, the left side becomes $\E P_2$
and the right side vanishes modulo $\ell^2$ by \eqref{UG}.
This proves all six congruences in \eqref{six} before we need
to evaluate either correction term.

To recover the next digit we return to \eqref{expand} and apply $U$
before reducing the modulus.
Since $GH^m\equiv G\bmod\ell$, the first congruence of \eqref{UG}
and the two assertions in \eqref{U2} show that $U^2F$ and
$U^2(FH)$ both vanish modulo $\ell^2$.
The last term of \eqref{expand} therefore makes no contribution
after the second selection, since \eqref{corr} gives
\[
       U^2(FL)\equiv\frac{U^2(FH)-U^2F}{2\ell}\equiv0\pmod\ell .
\]
Using \eqref{UF} in the middle term of \eqref{expand}, we are left with
\begin{equation}\label{middle}
           \E P_2\equiv \ell U(GH^m)-\ell^2 U(LG)\pmod{\ell^3}.
\end{equation}
We can evaluate both terms from the same difference, since
$H^m\equiv1+m(H-1)\bmod\ell^2$ and the subtraction of the two
congruences in \eqref{UG} gives $U(GH)-UG\equiv r\ell G\bmod\ell^2$.
It follows from this and \eqref{corr} that the two series on the
right of \eqref{middle} satisfy
\[
 U(GH^m)\equiv(1+m)r\ell G\pmod{\ell^2},\qquad
 U(LG)\equiv\tfrac12 rG\pmod\ell .
\]
The multiplier in \eqref{two} is therefore $c\equiv(m+\half)r\bmod\ell$,
which gives $3,5,4$ in the order of \eqref{data}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{third} from Proposition~\ref{input}]
To reach the next progression we must shift the index once more
before taking every $\ell$th coefficient.
Multiply \eqref{two} by $F=q^\delta\E^{\ell^2-1}$ and use the
divisibility of $P_2$ by $\ell^2$ to replace $\E^{\ell^2}$ on
the left by $V^2\E$.
The resulting congruence at the original precision is
\[
         q^\delta(V^2\E)P_2\equiv c\ell^2FG\pmod{\ell^3}.
\]
Applying $U$ to this congruence and using \eqref{UFG} gives
the desired progression in the form
\begin{equation}\label{thirdstep}
 (V\E)\sum_{n\ge0}p\big(\ell^3 n-(1+\ell^2)\delta\big)q^n
              \equiv c\ell^2 J\pmod{\ell^3}.
\end{equation}
At five and eleven the series $J$ vanishes, and the indices
at $n=1$ are $99$ and $721$, respectively.
At seven the right side of \eqref{thirdstep} is $245\Delta$, so
the coefficient of $q$ gives $p(243)\equiv245\bmod343$.
After one more application of $U$ the right side vanishes modulo
$343$ by \eqref{UG}, since $G=\Delta$ in this case.
The first partition number in the resulting progression has
index $7^4-100=2301$, which proves the remaining assertion.
\end{proof}

\section{A finite test for integral series}\label{spaces}
To prove Proposition~\ref{input} we need a bound on the number of
coefficients that determine a series in a given polynomial space.
Let $\M_k$ be the real span of the monomials $X^aY^b$ with
$a,b\ge0$ and $4a+6b=k$, taking an empty span to be zero.
Put $\Sspace_k=\Delta\M_{k-12}$, and denote by $\Sspace_k(\Z)$ the
elements with integral coefficients.
Our use of the weight $k$ refers throughout to these polynomial spaces.

\begin{lemma}\label{tri}
Let $k$ be a nonnegative integer and put $b_k=\lfloor k/12\rfloor$.
The following series form a basis of $\Sspace_k$,
\begin{equation}\label{basis}
        \Delta^j X^aY^\epsilon,\qquad
        12j+4a+6\epsilon=k,\quad j\ge1,\quad a\ge0,\quad
        \epsilon\in\{0,1\}.
\end{equation}
They form an integral basis of $\Sspace_k(\Z)$, and a series in
$\Sspace_k$ belongs to $N\Sspace_k(\Z)$ for a positive integer $N$
if its coefficients at $q,\ldots,q^{b_k}$ belong to $N\Z$.
Moreover $\Sspace_k$ consists exactly of the elements of $\M_k$
with zero constant term.
\end{lemma}
\begin{proof}
By the identity $X^3-Y^2=1728\Delta$, proved below in
Lemma~\ref{formal}, we may eliminate every power of $Y$ above the
first at the cost of introducing powers of $\Delta$.
Allowing also $j=0$ in \eqref{basis} thus gives a spanning family
for $\M_k$.
For fixed $j$ the remaining exponents are unique when they exist,
since reduction modulo four first determines $\epsilon$.
The initial terms $q^j$ have coefficient one and occur at distinct
indices, proving independence and the assertion about the constant term.
Subtracting these integral series successively in order of increasing
$j$ recovers all the coordinates from the indicated coefficients and
proves the divisibility test.
\end{proof}

For a real homogeneous polynomial $A$ of positive degree $d$ in
eight variables, put
\begin{equation}\label{lattice}
 \begin{gathered}
 D_8=\{x\in\Z^8:\textstyle\sum_i x_i\equiv0\pmod2\},\qquad
 L=D_8\cup\big((\half,\ldots,\half)+D_8\big),\\
 Q(x)=\tfrac12\norm x^2,\qquad
 \Theta_A(q)=\sum_{x\in L} A(x)q^{Q(x)} .
 \end{gathered}
\end{equation}
The lattice $L$ is the Gosset lattice $E_8$, and the coefficient
of $q^n$ is a weighted sum over its shell $Q(x)=n$.
We call $A$ harmonic if its Laplacian
$\sum_i\partial^2 A/\partial x_i^2$ vanishes.
Let $\T_k$ denote the real span of the series $\Theta_A$ for
harmonic $A$ of degree $d=k-4$.
The following proposition supplies the finite test for the operator $U$.

\begin{proposition}\label{stability}
For each weight in the list
\begin{equation}\label{weights}
             12,\ 16,\ 18,\ 20,\ 24,\ 30,\ 36,\ 60,\ 70,\ 80
\end{equation}
we have $\T_k=\Sspace_k$, and for each of our primes the operator
\begin{equation}\label{T}
                     T_{\ell,k}=U+\ell^{k-1}V
\end{equation}
maps $\Sspace_k(\Z)$ into itself.
Consequently, for $f,g\in\Sspace_k(\Z)$ and $1\le a\le3$,
the congruence $Uf\equiv g\bmod\ell^a$ holds if it holds at the
first $b_k$ positive indices.
\end{proposition}

We prove the inclusion $\T_k\subseteq\Sspace_k$ in
Section~\ref{theta} and the opposite inclusion for \eqref{weights}
in Section~\ref{span}.
The lattice count in Section~\ref{count} proves stability under
\eqref{T}.
The final assertion then follows from Lemma~\ref{tri} applied to
$T_{\ell,k}f-g$, since $k-1\ge3$ in every case.

\section{The weighted theta series of the Gosset lattice}\label{theta}
The special shape of $L$ in \eqref{lattice} allows us to work with
four one-variable theta series.
We give the formal identities in some detail, since they will account
both for the use of harmonic weights and for the bound in
Lemma~\ref{tri}.

\subsection{The odd theta series}
With $z$ an auxiliary variable, introduce the series
\begin{equation}\label{thetaeq}
 \theta(z)=\sum_{n\in\Z}(-1)^n q^{(n+1/2)^2/2}e^{(n+1/2)z},
 \qquad d_0=\theta'(0),
\end{equation}
where primes denote differentiation with respect to $z$.
Writing $w=e^z$, we shall use Jacobi's product in the form
\begin{equation}\label{jacobi}
 \theta(z)=q^{1/8}(w^{1/2}-w^{-1/2})\E
             \prod_{n\ge1}(1-q^nw)(1-q^nw^{-1}).
\end{equation}
To verify the product formally, let $E_r=\prod_{j=1}^r(1-q^j)$
be the partial product through $r$, with $E_0=1$.
The coefficient of $t^s$ in $\prod_{j=0}^{r-1}(1+tq^j)$ is
$q^{s(s-1)/2}E_r/(E_sE_{r-s})$ for $0\le s\le r$, as follows
by induction on multiplying by $1+tq^r$.
Take $r=2N$, put $t=-wq^{1-N}$ and divide by
$(-w)^Nq^{-N(N-1)/2}$, extracting this factor from the first
$N$ terms.
Writing $s=N+n$ in the resulting sum gives the finite identity
\[
 \prod_{j=1}^N(1-wq^j)(1-w^{-1}q^{j-1})
   =\sum_{n=-N}^N(-1)^n w^n q^{n(n+1)/2}
                       \frac{E_{2N}}{E_{N+n}E_{N-n}} .
\]
For fixed $n$ the quotient tends coefficientwise to $1/\E$, and
only finitely many $n$ contribute to any given coefficient of $q$.
Multiplying the limit by $q^{1/8}w^{1/2}\E$ gives \eqref{jacobi}
and in particular $d_0=q^{1/8}\E^3$.

Define the even Laurent series $\wp$ by removing the constant term
of a logarithmic derivative,
\begin{equation}\label{weier}
      h=2[z^2]\log\frac{\theta(z)}{d_0 z},\qquad
      \wp(z)=h-\left(\frac{\theta'(z)}{\theta(z)}\right)' .
\end{equation}
The logarithm of \eqref{jacobi} gives the explicit expansion
\begin{equation}\label{logtheta}
 \log\frac{\theta(z)}{d_0 z}
  =\log\frac{2\sinh(z/2)}{z}
     -2\sum_{j,t\ge1}\frac{q^{jt}}{t}\big(\cosh(tz)-1\big).
\end{equation}
For $s=4,6,8,10$ denote by $E_s^\circ$ the series
$1+\lambda_s\sum_{n\ge1}\sigma_{s-1}(n)q^n$, where the four
multipliers in order are $240,-504,480,-264$.
The first two series are $E_4^\circ=X$ and $E_6^\circ=Y$ in
the notation of \eqref{xy}.
Expanding the hyperbolic functions in \eqref{logtheta} and
differentiating twice gives
\begin{equation}\label{laurent}
 \wp(z)=z^{-2}+\frac{X}{240}z^2-\frac{Y}{6048}z^4
       +\frac{E_8^\circ}{172800}z^6
       -\frac{E_{10}^\circ}{5322240}z^8+O(z^{10}).
\end{equation}

\begin{lemma}\label{formal}
The Laurent series in \eqref{weier} satisfies the differential equations
\begin{equation}\label{diff}
 \wp''=6\wp^2-g/2,\qquad (\wp')^2=4\wp^3-g\wp-f,\qquad
                  g=X/12,\quad f=-Y/216 .
\end{equation}
The series introduced above consequently satisfy the three identities
\begin{equation}\label{ident}
      E_8^\circ=X^2,\qquad E_{10}^\circ=XY,\qquad
      X^3-Y^2=1728\Delta .
\end{equation}
\end{lemma}
\begin{proof}
We first establish the addition formula in the form
\begin{equation}\label{addition}
 \wp(u)-\wp(v)=-\frac{d_0^2\theta(u+v)\theta(u-v)}
                               {\theta(u)^2\theta(v)^2}.
\end{equation}
For this purpose put $w=e^u$ and regard $e^{v/2}$ as an indeterminate.
A shift of $u$ by $\log q$ means simply that $w$ is multiplied by $q$,
with $w^{1/2}$ multiplied by $q^{1/2}$.
Reindexing \eqref{thetaeq} gives
$\theta(u+\log q)=-q^{-1/2}w^{-1}\theta(u)$, so $\wp$ is unchanged
by this shift.

After multiplication by $\theta(u)^2$, both sides of \eqref{addition}
are Laurent series $C(w)$ satisfying $C(qw)=q^{-1}w^{-2}C(w)$.
Indeed the apparent denominator on the left disappears by the identity
$\theta^2\wp=h\theta^2-\theta\theta''+(\theta')^2$.
In these products the $q$-order of the coefficient of $w^j$ grows
at least quadratically in $|j|$, so the shifts and evaluations are
valid coefficientwise.
Writing $C(w)=\sum C_jw^j$ gives $C_{j+2}=q^{j+1}C_j$, leaving
at most two independent series over the field of Laurent series
in $q^{1/8}$ with coefficients rational in $e^{v/2}$.
Vanishing at $u=v$ imposes a nontrivial linear condition, since
$\theta(u)^2$ satisfies the shift rule and does not vanish there.
Both sides vanish at $u=v$ and both take the value $d_0^2$ at $u=0$,
proving \eqref{addition}.

Write $a_2=X/240$ and $a_4=-Y/6048$ for the first two regular
coefficients in \eqref{laurent}.
To compare the coefficients of $v^2$ in \eqref{addition}, the two
factors on the right after removal of $-v^{-2}$ have logarithms
\begin{align*}
 \log\frac{\theta(u+v)\theta(u-v)}{\theta(u)^2}
     &=(h-\wp(u))v^2-\wp''(u)v^4/12+O(v^6),\\
 \log\frac{d_0^2 v^2}{\theta(v)^2}
     &=-hv^2+a_2v^4/6+O(v^6).
\end{align*}
Exponentiating the sum of these logarithms and comparing the
coefficients of $v^2$ in \eqref{addition} gives
\[
             -a_2=-\wp(u)^2/2+\wp''(u)/12-a_2/6 ,
\]
which is the first equation of \eqref{diff} with $g=20a_2$.
The derivative of $(\wp')^2-4\wp^3+g\wp$ therefore vanishes, and
its constant term is $-28a_4$, giving $f=28a_4$.
Comparing coefficients at $z^4$ and $z^6$ in the first equation
gives $[z^6]\wp=a_2^2/3$ and $[z^8]\wp=3a_2a_4/11$, which prove
the first two identities of \eqref{ident} in view of \eqref{laurent}.

For the last identity we use the three even theta series
\begin{align*}
 a(z)&=\sum_{n\in\Z+1/2}q^{n^2/2}e^{nz},&
 b(z)&=\sum_{n\in\Z}q^{n^2/2}e^{nz},&
 c(z)&=\sum_{n\in\Z}(-1)^nq^{n^2/2}e^{nz}.
\end{align*}
In this section bare letters $a,b,c$ in theta identities denote
their values at zero.
We write $s=\pi i$ and $t=\half\log q$ for the shifts that replace
$w^{1/2}$ by $i w^{1/2}$ and $q^{1/4}w^{1/2}$ respectively.
To make such substitutions in \eqref{diff}, first clear the powers
of $\theta$ from the denominators.
Each coefficient in $q^{1/8}$ is then a Laurent polynomial in
$w^{1/2}$ and is determined by its Taylor expansion at $w^{1/2}=1$.
The shifted identities follow by the same quadratic growth of the
orders as in the proof of \eqref{addition}.
Reindexing the defining sum \eqref{thetaeq} after these
substitutions gives the three translates
\begin{equation}\label{translate}
 \begin{aligned}
  \theta(z+s)&=i a(z),\\
  \theta(z+s+t)&=i q^{-1/8}e^{-z/2}b(z),\\
  \theta(z+t)&=-q^{-1/8}e^{-z/2}c(z).
 \end{aligned}
\end{equation}
Jacobi's product now gives
\[
 abc=2q^{1/8}\E^3
   \left(\prod_{n\ge1}(1+q^n)(1-q^{2n-1})\right)^2=2d_0,
\]
where the product in parentheses is one by separation of the odd
and even factors.

Let $e_a,e_b,e_c$ be the values of $\wp$ at $s,s+t,t$ respectively.
Since the three functions in \eqref{translate} are even after removal
of the exponential factors, $\wp'$ vanishes at all three arguments.
The second equation in \eqref{diff} makes these values roots of
$4w^3-gw-f$, and substitution in \eqref{addition} gives
\begin{equation}\label{roots}
         e_b-e_a=c^4/4,\qquad e_c-e_a=b^4/4,\qquad
         e_c-e_b=a^4/4 .
\end{equation}
For example, at $u=s+t$, $v=s$ the product in the numerator of
\eqref{addition} is $\theta(2s+t)\theta(t)=-q^{-1/4}c^2$.
The denominator is $q^{-1/4}a^2b^2$, whence the first difference
is $d_0^2c^2/(a^2b^2)=c^4/4$.
For the other two differences take $(u,v)=(t,s)$ and $(t,s+t)$
and use the shift identities $\theta(z+2s)=-\theta(z)$ and
$\theta(s+2t)=q^{-1/2}\theta(s)$.
The three roots are therefore distinct, and on taking the product
of the squared differences we conclude that
\[
 \frac{X^3-Y^2}{1728}=g^3-27f^2
   =16(e_a-e_b)^2(e_b-e_c)^2(e_c-e_a)^2
   =\frac{16(abc)^8}{4^6}=d_0^8=\Delta .\qedhere
\]
\end{proof}

\subsection{Removal of the quadratic term}
We now show that $\T_k\subseteq\Sspace_k$ for every even $k>4$.
For $z=(z_1,\ldots,z_8)$, separating the two cosets of $D_8$ and
imposing the parity condition in each gives
\begin{equation}\label{four}
 \sum_{x\in L}q^{Q(x)}e^{\ip{x}{z}}
   =\frac12\left(\prod_i a(z_i)+\prod_i b(z_i)
                      +\prod_i c(z_i)+\prod_i\theta(z_i)\right).
\end{equation}
The terms involving $b,c$ select the integral vectors with even
coordinate sum, while those involving $a,\theta$ select the vectors
with coordinates $x_i=n_i+1/2$ for which $\sum n_i$ is even.
Replacing each variable of $A$ by the corresponding partial
derivative and evaluating at $z=0$ gives $\Theta_A$ on the left.

For this operation we may multiply each of the four one-variable
series by $\exp(-hz_i^2/2)$ without changing the answer.
Indeed, under the pairing $(A,B)\mapsto A(\partial)B(0)$, multiplication
by $\sum z_i^2$ in the second argument is adjoint to the Laplacian in
the first, as one sees on monomials.
The difference produced by the common exponential factor is divisible
by $\sum z_i^2$, so every harmonic $A$ annihilates it.

To keep track of the remaining coefficients, assign weight two to
each $e_\nu$ and weights four and six to $g$ and $f$.
For each of the symbols $\nu=a,b,c$ write $u_\nu$ for the
corresponding shift $s,s+t,t$ in \eqref{translate} and define
\[
       R_\nu(z)=e^{-hz^2/2}\frac{\nu(z)}{\nu(0)},\qquad
       R_0(z)=e^{-hz^2/2}\frac{\theta(z)}{d_0 z}.
\]
Taking two logarithmic derivatives eliminates the exponential
factors in \eqref{translate} and gives, by \eqref{weier},
\[
 (\log R_\nu)''=-\wp(z+u_\nu),\qquad
 (\log R_0)''=z^{-2}-\wp(z).
\]
In the first equation the translated series has initial data
$e_\nu,0$ and satisfies the first equation of \eqref{diff}.
Consequently its coefficient of $z^j$ is a polynomial in
$e_\nu,g,f$ of weight $j+2$, given by the same polynomial for
all three choices of $\nu$.
For the second equation, the coefficients of $\wp$ through $z^4$
are given by \eqref{laurent}, and the coefficient of $z^j$ for even
$j\ge6$ is determined recursively with multiplier $j(j-1)-12\ne0$
by comparison at $z^{j-2}$.
The recursion gives weight $j+2$ at $z^j$ also in this case,
with $g$ and $f$ as the only variables.
Since all the $R_\nu$ and $R_0$ are even with constant term one,
integration twice and exponentiation give coefficients of weight $j$
at $z^j$ in the normalized series themselves.

Consider the terms of total degree $d=k-4$ on the right of
\eqref{four} after the common multiplication.
In each of the first three products the constant multiplier
$\nu(0)^8$ equals $16$ times the squared difference of the two
roots other than $e_\nu$, by \eqref{roots}.
Thus the sum of the three contributions is symmetric in $e_a,e_b,e_c$
and has weight $d+4$.
The elementary symmetric functions of these roots are $0,-g/4,f/4$,
so each coefficient belongs to $\M_{d+4}$.
The last product vanishes in degrees below eight, and for $d\ge8$
the factor $d_0^8\prod_i z_i=\Delta\prod_i z_i$ leaves
degree $d-8$ in the $R_0$ factors, again giving weight $d+4$.
Applying $A(\partial)$ proves $\Theta_A\in\M_k$, and its constant
coefficient in $q$ vanishes since $A(0)=0$.
This proves the required inclusion by Lemma~\ref{tri}.

\section{A spanning family of harmonic polynomials}\label{span}
To obtain the reverse inclusion for the ten weights in
Proposition~\ref{stability}, it suffices to vary two coordinates
of a single vector while keeping their sum fixed.

For $1\le j\le6$ take $v(j)=(1,1,1,1,1,1,j,-6-j)$ and write
$v_i$ for its coordinates.
We use these coordinates to define the following polynomial of degree $d$,
\begin{equation}\label{poly}
     A_{d,j}(x)=[T^d]\prod_{i=1}^8
          \left(\sum_{r\ge0}\frac{v_i^r(2x_iT)^{2r+1}}{(2r+1)!}\right).
\end{equation}
Twice differentiating the $i$th factor in $x_i$ multiplies it by
$4v_iT^2$, and $\sum_i v_i=0$.
Thus $A_{d,j}$ is a homogeneous harmonic polynomial of degree $d$,
odd in each of its variables.

In the shell sums, reflection of the first coordinate cancels
the entire contribution from $D_8$.
On the other coset we can write each coordinate in the form
$2x_i=\epsilon_i(2t_i+1)$ with $\epsilon_i=\pm1$ and $t_i\ge0$.
The parity condition on $\sum_i(x_i-1/2)$ prescribes the product
of the signs to be $(-1)^{\sum_i t_i}$, leaving $2^7$ choices.
Since $Q(x)=1+\sum_i t_i(t_i+1)/2$, we now obtain the
factorization below, with $v$ denoting a scalar in the first line,
\begin{align}
 B_v(T,q)&=\sum_{r,t\ge0}
       \frac{(-1)^t v^r(2t+1)^{2r+1}}{(2r+1)!}
                      T^{2r+1}q^{t(t+1)/2},\label{B}\\
 2^{-7}\Theta_{A_{d,j}}&=q[T^d]B_1(T,q)^6B_j(T,q)B_{-6-j}(T,q).
                                                        \label{rows}
\end{align}

For each $k$ in \eqref{weights}, the basis \eqref{basis} has
exactly $b_k$ elements, one for each $1\le i\le b_k$.
Use $d=k-4$ in \eqref{rows} and form the square matrix
\[
     C_k=\left(2^{-7}[q^i]\Theta_{A_{k-4,j}}\right)_
                           {1\le j,i\le b_k},
\]
with $j$ indexing the rows.
The determinants obtained by multiplication in \eqref{rows} are
\begin{equation}\label{det}
 \begin{array}{c|rrrrrrrrrr}
 k&12&16&18&20&24&30&36&60&70&80\\ \hline
 b_k&1&1&1&1&2&2&3&5&5&6\\
 \det C_k\bmod101&1&76&53&14&33&89&100&39&9&50
 \end{array}.
\end{equation}
All factorials involved have arguments at most $76$, so reduction
modulo $101$ is legitimate even though the polynomials have rational
coefficients.
For clarity, the largest of these matrices is
\[
 C_{80}\equiv
 \begin{pmatrix}
 47&37&1&66&75&38\\
 18&22&59&73&60&78\\
 11&88&16&58&69&0\\
 60&31&40&15&88&41\\
 98&27&65&88&96&21\\
 91&0&94&39&30&30
 \end{pmatrix}\pmod{101}.
\]
One can obtain the entire table by retaining only $t=0,1,2$ in
\eqref{B}, since $t=3$ already gives an exponent six before
multiplication by the initial $q$.
More explicitly, start with $D_{0,0}=1$ and all other entries zero.
For each successive coordinate $v$ replace the array by
\begin{equation}\label{algorithm}
 D'_{a,b}=\sum_{\substack{1\le h\le a\\h\ {\rm odd}}}
 \frac{v^{(h-1)/2}}{h!}
     \big(D_{a-h,b}-3^hD_{a-h,b-1}+5^hD_{a-h,b-3}\big),
\end{equation}
taking entries at negative indices to be zero.
After eight steps the entry $D_{k-4,i-1}$ gives column $i$
in the row corresponding to $v(j)$.
All determinants in \eqref{det} are nonzero, so the harmonic
series span $\Sspace_k$ in every weight listed there.

\section{The count of scaled lattices}\label{count}
It remains to explain why the spaces of weighted shell sums are stable
under $T_{\ell,k}$.
We do this by counting the occurrences of each vector of a given
shell in certain sublattices of index $\ell^4$.

\subsection{A geometric fact in rank eight}
By a lattice we mean the integer span of a linearly independent set
of vectors in Euclidean space.
Its covolume is the volume of a fundamental parallelepiped in its span,
and we write $\det M$ for the square of the covolume of $M$.
Passing to a sublattice of finite index multiplies the covolume by
the index, as one sees by taking the union of the translates of a
fundamental cell by coset representatives.
For a lattice with integral inner products the dual $M^*$ consists
of the vectors in its span pairing integrally with $M$, and
$[M^*:M]=\det M$.
Indeed, in a basis with Gram matrix $B$ the dual has coordinate
lattice $B^{-1}\Z^{\operatorname{rank}M}$, which gives the index
by the covolume formula.

\begin{lemma}\label{unique}
Every lattice $K$ of covolume one in $\R^8$ on which $Q$ is
integer valued is isometric to $L$.
\end{lemma}
\begin{proof}
Polarization gives integral inner products, so the covolume condition
implies $K^*=K$.
Suppose we have already found $j<8$ orthogonal vectors $r_i$ of squared
length two in $K$, allowing $j=0$ to begin the induction.
Write $D=\sum_i\Z r_i$ for their span over the integers, and set
$M=K\cap D^\perp$ and $s=8-j$.
Since $2x-\sum_i\ip{x}{r_i}r_i$ belongs to $M$ for every $x\in K$,
we have $2K\subseteq D\oplus M\subseteq K$ and $M$ has rank $s$.
Pairing with the $r_i$ modulo two has kernel $D\oplus M$, because
the projection of $x$ onto their span is
$\frac12\sum_i\ip{x}{r_i}r_i$.
Since the image has at most $2^j$ elements, the index formula
and orthogonality give $2^j\det M=[K:D\oplus M]^2\le 2^{2j}$.
On the other hand, dualizing the first inclusion gives
$D^*\oplus M^*\subseteq\half K$, so $2M^*\subseteq M$ and
$\det M=[M^*:M]\le2^s$.

The covolume of $M$ is therefore at most $2^{\min(s,8-s)/2}$,
strictly less than the volume of the open unit ball in its span.
For the last inequality, use $V_1=2$, $V_2=\pi$ and
$V_s=2\pi V_{s-2}/s$, obtained by integrating in two coordinates.
For $s=3,\ldots,8$ this gives the successive volumes
\[
 \frac{4\pi}3,\quad\frac{\pi^2}2,\quad\frac{8\pi^2}{15},\quad
 \frac{\pi^3}6,\quad\frac{16\pi^3}{105},\quad\frac{\pi^4}{24},
\]
for which the bound $\pi>3$ suffices throughout.
Cutting the ball along the translates of a fundamental cell of $M$
and returning the pieces to that cell forces two pieces to overlap.
The corresponding distinct points of the ball differ by a vector of
$M$ of positive even squared length less than four.
This vector has squared length two and extends our orthogonal set.

After eight steps $D\subseteq K\subseteq D^*=\half D$, and
$K/D$ corresponds to a binary subspace $C$ of dimension four,
since $[K:D]=16$.
In the basis $r_i/2$ the quadratic form is $\sum_i x_i^2/4$, so
every word of $C$ has weight divisible by four.
Since the inner product in that basis is $\sum_i x_i y_i/2$,
integrality implies $C\subseteq C^\perp$ for the binary dot product
and hence $C=C^\perp$ by dimension.
The all-ones word is perpendicular to every word and may therefore
serve as the first row of a basis matrix.
Two equal columns would give a word of weight two in $C^\perp$,
which is impossible.
The last three rows of the basis matrix therefore have all eight
binary triples as columns, each occurring once.
This determines $C$ up to permutation and hence $K$ up to isometry,
since $K$ is the full inverse image of $C$ in $\half D$.

Finally $D_8$ has index two both in $\Z^8$ and in $L$,
giving $L$ covolume one.
On $D_8$ the integrality of $Q$ follows by reducing squares modulo
two, and on the second coset it follows from
$Q(x+(\half,\ldots,\half))=Q(x)+\half\sum_i x_i+1$.
Thus $L$ has the required properties, completing the proof.
\end{proof}

\subsection{Counting the inverse images}
The quadratic space obtained by reducing $L$ modulo the odd prime
$\ell$ admits coordinates
\begin{equation}\label{split}
     L/\ell L=\F_\ell^4\oplus\F_\ell^4,\qquad
                      \overline Q(u,v)=u\cdot v .
\end{equation}
Indeed, the eight vectors $e_{2i-1}\pm e_{2i}$ for $1\le i\le4$
have Gram matrix $2I_8$ and form a basis modulo $\ell$ in which
$\overline Q$ is the sum of eight squares.
The sets of values of $a^2$ and $-1-b^2$ each have
$(\ell+1)/2$ elements, so we may choose $a,b$ with $a^2+b^2=-1$.
In each block of four coordinates the vectors $(1,0,a,b)$ and
$(0,1,-b,a)$ span a plane on which the form vanishes.
Since the polar form has invertible Gram matrix $2I_8$ in the
chosen basis, the four independent vectors $w_i$ so obtained admit
partners $w'_j$ pairing to $\delta_{ij}$.
Pairing with each $w_i$ proves that the eight vectors form a basis.
In this basis the form is $u\cdot v+v^{\mathsf T}Bv$ for a matrix $B$,
and replacing $u$ by $u+Bv$ proves \eqref{split}.

For each $4\times4$ alternating matrix $T$ over $\F_\ell$ take its
graph $v=Tu$, and include $\ell^3$ copies of the subspace $u=0$.
Since $u\cdot Tu=0$, this gives a multiset $\W$ of $\ell^6+\ell^3$
four-dimensional subspaces on which $\overline Q$ vanishes.
For $u\ne0$ and $u\cdot v=0$, the equation $Tu=v$ has exactly
$\ell^3$ solutions.
After a permutation making $u_1\ne0$, choose the three entries
above the diagonal in the lower three by three block freely.
The last three rows determine the rest of $T$ and the first equation
follows from $u\cdot(Tu-v)=0$.
The vertical copies give the same multiplicity when $u=0$ and
$v\ne0$, whereas zero belongs to all the subspaces.

For $W\in\W$ let $M_W$ be the inverse image of $W$ under reduction
modulo $\ell L$.
As $[L:M_W]=\ell^4$ and $\ell\mid Q(x)$ for $x\in M_W$, the
lattice $\ell^{-1/2}M_W$ has covolume one and $Q$ takes only
integer values on it.
Lemma~\ref{unique} therefore gives $M_W=\sqrt\ell\,U_W L$ for
some orthogonal transformation $U_W$.
For a harmonic homogeneous polynomial $A$ of degree $d=k-4$, summing
$A(x)$ over the vectors of $M_W$ with $Q(x)=\ell n$ and then
over $W$ gives
\begin{equation}\label{correspond}
        (U+\ell^{k-1}V)\Theta_A
           =\frac{\ell^{d/2}}{\ell^3}
                         \sum_{W\in\W}\Theta_{A\circ U_W}.
\end{equation}
To see the second term on the left, each vector occurs $\ell^3$
times with an extra $\ell^6$ copies precisely for $x=\ell y\in\ell L$.
Then $Q(y)=n/\ell$ and $A(x)=\ell^d A(y)$, giving the exponent
$3+d=k-1$ after division by $\ell^3$.
On each individual lattice the substitution $x=\sqrt\ell\,U_W y$
gives the right side of \eqref{correspond}.
Orthogonal changes of variables preserve harmonicity by the chain
rule, so $T_{\ell,k}$ preserves $\T_k$.
Since it also preserves integrality of coefficients, the preceding
two sections complete the proof of Proposition~\ref{stability}.

\section{The finite calculations}\label{tests}
We now prove Proposition~\ref{input} by applying the preceding test
to a small number of series in each weight.
Denote the weights of $F$ and $G$ by $K=12\delta$ and $w=\wt(G)$,
respectively, so that $K=w+m(\ell-1)$ and $\wt(H)=\ell-1$.
For a series $f$ write $[f]_a$ for the list of its first $a$
positive coefficients.
All entries in the next two tables are residues modulo the prime
in the first column.

\subsection{The first selection}
A basis in weight $K$ is given by
$B_j=\Delta^j X^{3(\delta-j)}$ for $1\le j\le\delta$.
For each prime the matrix with entries $[q^{\ell i}]B_j$ for
$1\le i,j\le\delta$ is zero modulo $\ell$.
The remaining comparisons for \eqref{UF} and \eqref{UG} involve the
following short lists of coefficients,
\begin{equation}\label{testdata}
\begin{array}{c|rr|c|c|c}
 \ell&K&w &[UF]_\delta/\ell &[UG]_1/\ell&
       [U(GH)]_{b_{w+\ell-1}}/\ell\\ \hline
 5&12&12&(1)&(1)&(2)\\
 7&24&12&(1,4)&(2)&(4)\\
 11&60&20&(1,5,8,8,9)&(7)&(3,4)
\end{array}.
\end{equation}
In this table division means that the coefficients were first computed
modulo $\ell^2$ and the resulting multiples of $\ell$ then divided
by $\ell$.
For example, the coefficients of $\Delta^5$ at $11,22,33,44,55$
are $11,55,88,88,99$ modulo $121$, respectively.
The coefficients of $\Delta X^2(XY)^4$ at $1,2,3,4,5$ reduce to
$1,5,8,8,9$ modulo eleven.
For five and seven the fourth column likewise agrees with
$[GH^m]_\delta$ after reduction modulo the corresponding prime.
The fifth column gives $r$ since $[q]G=1$, and the last gives
$2r[GH]_{b_{w+\ell-1}}$, with $[GH]_2\equiv(1,5)$ at eleven.

For these computations one needs only the usual convolution
$\sum_{i=0}^n a_i b_{n-i}$ of two coefficient lists, starting
from the divisor sums in \eqref{xy} and the identity
\begin{equation}\label{compute}
        \Delta=q\left(\sum_{t\ge0}(-1)^t(2t+1)
                                 q^{t(t+1)/2}\right)^8,
\end{equation}
obtained by pairing the terms of $\theta'(0)$ in \eqref{thetaeq}.
For \eqref{testdata} and the three zero matrices one may discard
terms above $q^{55}$ at every multiplication.

The weights involved are $K$, $w$ and $w+\ell-1$, all in
\eqref{weights}, with $b_w=1$ in each case.
Proposition~\ref{stability} consequently proves \eqref{UF}, \eqref{UG}
and the stronger divisibility assertion
\begin{equation}\label{kill}
             T_{\ell,K}\Sspace_K(\Z)\subseteq\ell\Sspace_K(\Z).
\end{equation}

\subsection{The second selection and the gain of precision}
Multiplication by $H$ takes the basis $B_j$ to an integral basis of
$\Sspace_{K+\ell-1}(\Z)$, of weight $16,30,70$ respectively.
Indeed in each case these products are precisely the monomials in
\eqref{basis} for the new weight, with the same range of $j$.
As $H\equiv1\bmod\ell$, the initial coefficient matrices for their
images under $U$ are unchanged modulo $\ell$.
The same finite test therefore proves \eqref{kill} with $K$
replaced by $K+\ell-1$.
Applying the two inclusions twice gives $U^2F\equiv U^2(FH)\equiv0$
modulo $\ell^2$, since $T_{\ell,k}$ and $U$ agree modulo $\ell^3$
on integral series in all these weights.

To sharpen the assertion for $F$, the congruence \eqref{UF}
and Lemma~\ref{tri} show that
\[
                D=\frac{T_{\ell,K}F-\ell GH^m}{\ell^2}
                                  \ \in\ \Sspace_K(\Z).
\]
By \eqref{kill} we have $UD\equiv0\bmod\ell$, so applying $U$
before discarding the error $\ell^2D$ gives
$U^2F\equiv\ell U(GH^m)\bmod\ell^3$.
This is the extra power required in \eqref{U2}.

\subsection{The third selection}
It remains to apply the same test to $FG$ in weight $K+w$.
Formula \eqref{compute} and the divisor sums in \eqref{xy} give
\begin{equation}\label{lasttable}
\begin{array}{c|c|c|c|c}
 \ell& FG& K+w& b_{K+w}&[U(FG)]_{b_{K+w}}\\ \hline
  5&\Delta^2&24&2&(0,0)\\
  7&\Delta^3&36&3&(1,4,0)\\
 11&\Delta^6X^2&80&6&(0,0,0,0,0,0)
\end{array}.
\end{equation}
At seven the proposed answer $\Delta$ has lower weight, so we
compare with $\Delta Y^4$ of weight $36$, which reduces to $\Delta$
modulo seven and has the indicated first three residues.
At eleven the last coefficient required is that of $q^{66}$ in
$\Delta^6X^2$.
Proposition~\ref{stability} now proves \eqref{UFG}, completing the
proof of Proposition~\ref{input} and hence of Theorem~\ref{main}
and Corollary~\ref{third}.

We can now identify the coefficient responsible for the exceptional
behavior at seven.
It is $[q^7]\Delta^3\equiv1\bmod7$, whose contribution to
\eqref{thirdstep} survives as the entire series $245\Delta$ until
the next selection of coefficients.

\subsection*{Verification of the tables}
A Python program included in the source file reproduces
\eqref{det}, \eqref{testdata}, the three zero matrices and
\eqref{lasttable} using only integer arithmetic.
It implements \eqref{algorithm} modulo $101$ and computes $\Delta$
directly from the Euler product as a separate check on
\eqref{compute}.
The opening comments give the command for running the program
with the Python standard library.

\section*{Acknowledgment}
The author used OpenAI's ChatGPT to develop the argument, search the
literature, check the calculations, and prepare the manuscript.

\end{document}